\documentclass[11pt]{amsart}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage[utf8]{inputenc}\usepackage[T1]{fontenc}\usepackage{lmodern}\usepackage[american]{babel}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,graphicx,xcolor,microtype,enumitem,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}{Lemma}\newtheorem{corollary}{Corollary}
\theoremstyle{definition}\newtheorem{definition}{Definition}
\title[How many black cells prevent the highway?]{What is the smallest number of black cells required to prevent Langton's ant from building a 104-step ``highway''?}
\author{Ruihua Lucas Cao Hu}
\thanks{ORCID: \href{https://orcid.org/0009-0005-5066-1207}{0009-0005-5066-1207}}
\date{January 3, 2027}
\begin{document}
\begin{abstract}
Let \(N_{\min}\) be the smallest number of black cells on a finite grid for which Langton's ant does not build a 104-step ``highway.'' It is known that \(N_{\min}\le 9\), and Naskręcki produced a computer-assisted proof that \(N_{\min}\ge 5\). Here we search for grids with up to 8 black cells, placed anywhere, that build a ``square'' spiral like the small grids that are already known. The area covered by Langton's ant grows either regularly or irregularly, and there are only finitely many irregular growths for such a spiral. We show that the grids with up to \(K\) cells and up to \(B\) irregular growths form a finite tree (provided that no smaller grid among them forms a spiral), and we analyze parts of this tree. No grid with up to 8 cells, at most 4 of them in its core, and up to 20 irregular growths forms such a spiral. Three of the seven known 9-cell non-highway grids have exactly these values (4 core cells and 20 irregular growths). Under further restrictions, our searches cover up to 26 irregular growths, and for 5-cell grids they cover up to 40, apart from a small number of grids that grew too slowly to be followed. Nobody else has yet reproduced these results. They do not determine \(N_{\min}\): a spiral with more irregular growths is not excluded, and neither is a grid that avoids the highway in a different way.
\end{abstract}
\maketitle

\section{Introduction}

Langton's ant \cite{r1} turns right on a white cell and left on a black cell, inverts the color of the cell and then moves on. Starting from an all-white grid, it ends up building an infinite ``highway'' of 104 repeating steps, which moves the ant by two cells in both directions. For many years it was believed that this behavior occurs for any finite grid. However, Gundersen \cite{r2} showed in December 2026 that this is not the case: on a grid containing 741 black cells, Langton's ant creates a growing ``square'' spiral. An independent verification of this result can be found in \cite{r3}.

A ``non-highway'' grid is a finite grid for which Langton's ant, starting at \((0,0)\) and facing north, never enters a highway. Let \(N_{\min}\) denote the smallest number of black cells on such a grid. Some key results concerning \(N_{\min}\) are given in Table~\ref{t1} (from Naskręcki's survey \cite{r4}).

We know that \(5\le N_{\min}\le 9\), so four values (5, 6, 7 and 8) are still open. Seven 9-cell non-highway grids are known: 9 and 9d to 9g are due to Naskręcki, while 9b and 9c are due to Balieiro. The Lean proofs in Table~\ref{t1} apply to 9, 9b and 9c.

Several results exclude small grids close to Langton's ant or close to known non-highway grids. Osaki's counts \cite{r12} show that up to 8 black cells within an \(11\times 11\) square around Langton's ant always lead to a highway. Likewise, so do up to 6 black cells that fit within a \(13\times 13\) square together with Langton's ant. Furthermore, an 8-cell non-highway grid would share at most 5 cells with each of the seven 9-cell non-highway grids (assuming that Langton's ant starts at the same point on each grid), as shown by Boersma \cite{r13}. Searches for 8 cells by Balieiro \cite{r7} and by cyj-hashtag \cite{r14} found nothing, but they use limits or filters and are not proofs.

\begin{table}[htbp]\small\centering\caption{Known bounds on \(N_{\min}\), January 2, 2027.}\label{t1}
\begin{tabular}{@{}p{.9in}p{2in}p{3in}@{}}\toprule
Bound & Source & Method \\ \midrule
\(N_{\min}\le 741\) & Gundersen \cite{r2} & Lean proof \\
\(N_{\min}\le 12\) & Cai \cite{r5} & Lean proof \\
\(N_{\min}\le 10\) & offroad-ant \cite{r6} & Lean proof \\
\(N_{\min}\le 9\) & Naskręcki \cite{r4}, Balieiro \cite{r7} & Lean proof \\
\(N_{\min}\ge 2\) & Ke \cite{r8} & Lean proof \\
\(N_{\min}\ge 3\) & imfinn \cite{r9} & Lean proof (and compiled code) \\
\(N_{\min}\ge 4\) & Qunxing \cite{r10} & Computer-assisted (confirmed by another program) \\
\(N_{\min}\ge 5\) & Naskręcki \cite{r11} & Computer-assisted (no complete human review yet) \\
\bottomrule\end{tabular}\end{table}

\textbf{What we do.} We look for a spiral of the recognized type with at most 8 cells, placed anywhere. Grids can be associated with a tree (Section 2). Regular and irregular growth events are defined in Section 3. Section 4 explains why our search is finite and defines the conditions that we use. Results are presented in Section 5 and near misses in Section 6. Three methods for lowering the cost of a proof for 5 cells are discussed in Section 7. Section 8 describes our program, its checks and its problems. Older results of ours, some of which have been improved by others, are summarized in Section 9.

\textbf{What we do not do.} We do not determine \(N_{\min}\), and we do not improve the bounds in Table~\ref{t1}.

\section{Grids and trees}

A cell retains its original color until Langton's ant reads it. A ``run'' of Langton's ant is therefore determined by the colors of the cells at the times when they are read for the first time. A grid is ``fully read'' if Langton's ant reads all of its black cells.

\begin{theorem}

A fully read grid with \(n\) black cells is determined by the times \(t_1<t_2<\dots<t_n\) at which its black cells are first read. A sequence of times arises in this way if and only if each \(t_i\) is a first reading of a cell in the run on the grid comprising the first \(i-1\) cells.
\end{theorem}

\begin{proof}

Let \(c_i\) be the cell read at time \(t_i\) and let \(Y_i=\{c_1,\dots,c_i\}\). Prior to time \(t_i\), Langton's ant has not read any black cell of the grid outside \(Y_{i-1}\) for the first time. Thus, the runs on the whole grid and on \(Y_{i-1}\) are identical up to its arrival at time \(t_i\). Consequently, \(c_i\) is the cell at which the run on \(Y_{i-1}\) stands at time \(t_i\), and this is a first reading for that run. By induction, the times determine all of the cells. Conversely, given such a sequence of times, we define \(c_i\) and \(Y_i\) in the same way. The run on \(Y_i\) agrees with that on \(Y_{i-1}\) up to time \(t_i\), and so the run on \(Y_n\) first reads its black cells exactly at times \(t_1,\dots,t_n\).
\end{proof}

Hence, the fully read grids form a tree. The root of this tree is the empty grid. The children of a grid are obtained by making one further cell black, a cell which Langton's ant reads for the first time after reading the last black cell of the grid. We list the cells of a grid in the order in which Langton's ant reads them. Unread black cells do not affect the run, and so it is sufficient to consider fully read grids.

\begin{theorem}

If \(X\) is a non-highway grid with \(n=N_{\min}\) cells, then \(X\) is fully read, and removing its last cell gives a grid with \(n-1\) cells that ends in a highway.
\end{theorem}

\begin{proof}

If some cell of \(X\) was never read, then removing that cell would not affect the run, and \(X\) would not be minimal. The second part is a consequence of the minimality of \(n\).
\end{proof}

\section{Corners and irregular growth}

Let \(R_t\) be the smallest rectangle containing all cells on which Langton's ant has stood up to time \(t\). A ``growth event'' is a step that takes Langton's ant outside this rectangle. As the path of Langton's ant is unbounded for any finite grid \cite{r15}, there are infinitely many growth events.

R denotes a turn on a white cell and L denotes a turn on a black cell.

\begin{definition}

A ``regular corner'' comprises two growth events, ten steps apart, such that

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  the last 18 turns of Langton's ant up to the first growth event are \mbox{RLRRRRLLLLRLRRRRLR};
\item
  the last 10 turns up to the second growth event are \mbox{RRRLLLLRLR};
\item
  the previous pair with (a) and (b) did not end on the same side of the rectangle exactly 104 steps previously.
\end{enumerate}
\end{definition}

Both growth events of a regular corner are ``regular,'' and so are all growth events with property (a), even if they are not followed by a second growth event. All other growth events are ``irregular.''

For the small spirals, this is what Langton's ant does each time it turns around a corner of the square. Condition (c) is required because both of these strings of turns also occur in the highway.

\begin{lemma}

A run that ends in a highway has infinitely many irregular growth events.
\end{lemma}

\begin{proof}

Up to symmetry there is only one 104-periodic highway \cite{r16}, and its turns may be taken from the run on the empty grid, where the highway commences at step 9977. Once Langton's ant has passed the older cells, each period has the same four growth events (two on each of two sides). Direct computation shows that one of these events has property (a). The event 10 steps later has property (b) but violates (c), as the previous pair of events ended on the same side one period previously. The other two events have neither property. Therefore, each period contains three irregular events.
\end{proof}

\begin{definition}

A grid is a ``regular spiral'' if its run has only finitely many irregular growth events.
\end{definition}

By Lemma 1, a regular spiral is a non-highway grid. However, it is not known whether a grid can avoid a highway in some other way. For example, our definition does not describe the corners of Gundersen's first 741-cell spiral.

\begin{definition}

For a fully read regular spiral \(X\), its ``core'' comprises the cells read by Langton's ant up to and including the step of the final irregular growth event. Later cells are its ``repairs.''
\end{definition}

Table~\ref{t2} provides these values for the seven 9-cell grids. We recalculated them using a separate program that uses only the rules governing Langton's ant. For each grid, 200,000 steps were analyzed. After the final irregular growth event, all of the growth events in these runs are regular.

\begin{table}[htbp]\small\centering\caption{The seven known 9-cell grids. The wait is the time between two growth events, divided by \(w+h+10\), where \(w\times h\) is the size of the rectangle at that time.}\label{t2}
\begin{tabular}{@{}lrrrrrr@{}}\toprule
Grid & \shortstack[r]{Irregular\\growth events} & \shortstack[r]{Step of\\final event} & \shortstack[r]{Core\\cells} & Repairs & \shortstack[r]{Corners before\\final two cells} & \shortstack[r]{Longest\\wait} \\ \midrule
9 & 20 & 663 & 4 & 5 & 11, 15 & 4.06 \\
9b & 20 & 663 & 4 & 5 & 7, 7 & 4.06 \\
9c & 20 & 663 & 4 & 5 & 7, 15 & 4.06 \\
9d & 24 & 778 & 6 & 3 & 7, 15 & 8.06 \\
9e & 24 & 778 & 6 & 3 & 7, 15 & 7.90 \\
9f & 24 & 778 & 6 & 3 & 11, 15 & 8.06 \\
9g & 24 & 778 & 6 & 3 & 11, 15 & 7.90 \\
\bottomrule\end{tabular}\end{table}

The sixth column indicates how many regular corners in a row have been completed at the times when the final two cells of a grid are read. This number is never below seven, which is why we impose a run condition in the next section.

\section{Why the search is finite}

\begin{theorem}

Let \(K\ge 1\) and \(B\ge 0\). Suppose that no grid with fewer than \(K\) cells is a regular spiral with at most \(B\) irregular growth events. Then there is a finite list of fully read grids with at most \(K\) cells that includes all regular spirals with at most \(K\) cells and at most \(B\) irregular growth events, apart from unread cells.
\end{theorem}

\begin{proof}

Let \(X\) be such a spiral. By assumption (and noting that unread cells may be ignored), \(X\) has exactly \(K\) cells and is fully read. Let \(Y_k\) denote the grid comprising the first \(k\) cells of \(X\), for \(k<K\). By assumption, \(Y_k\) has more than \(B\) irregular growth events. Let \(b(Y_k)\) denote the step of its irregular growth event number \(B+1\). The runs on \(X\) and \(Y_k\) are identical up to the time \(t_{k+1}\) at which the next cell is read. If this time were after \(b(Y_k)\), then \(X\) would also have more than \(B\) irregular growth events. Therefore, \(t_{k+1}\le b(Y_k)\), and there are only finitely many options for the next cell. Induction on \(k\) gives the result.
\end{proof}

The search follows this proof. Each grid is followed until its irregular growth event number \(B+1\). Each cell read for the first time on this path produces a child of the grid, and then the grid is abandoned. No window around Langton's ant is required. If all grids are abandoned in this way, then there is no regular spiral with at most \(K\) cells and at most \(B\) irregular growth events.

However, the tree grows rapidly with \(B\), and so we also analyze parts of it. Two conditions are used.

\textbf{Core condition (\(M\)).} A grid has at most \(M\) core cells. Thus, once cell number \(k>M\) has been read, a grid is abandoned at its next irregular growth event. Nothing is lost: if a spiral has at most \(M\) core cells, then its cell number \(k>M\) is a repair, and there is no irregular growth event after that cell.

\textbf{Run condition (\(R\)).} For grids with at most 8 cells, cells 7 and 8 are only read at times when at least \(R\) regular corners in a row have been completed since the last irregular growth event. This is a restriction on the grids, suggested by Table~\ref{t2}. It is not a consequence of the minimality of a grid.

\textbf{Waiting.} A limit is also required for grids that do not grow for a long period of time. We abandon a grid when \(100\,(w+h+10)\) steps have passed without a growth event, and we count such grids as ``given up.'' If the count is zero, then the limit played no role and our result holds without it. However, a small number of grids were given up in some of our searches. These grids, and grids that differ from them only in cells read later, are not covered.

\section{Results}

\begin{theorem}[computer-assisted]

Let \(X\) be a grid with at most \(K\) black cells, placed anywhere. For each of the rows (a) to (h) of Table~\ref{t3}, \(X\) is not a regular spiral with at most \(B\) irregular growth events that satisfies the conditions in that row. For rows with a nonzero number under ``Given up,'' this holds except for the grids mentioned at the end of Section 4.
\end{theorem}

\begin{table}[htbp]\small\centering\caption{Our searches. ``Checked'' is the number of branches that the processor repeated after the graphics card; all of them agreed. Rows (a) and (b) were searched twice, with the same result. Numbers marked \(\le\) are upper limits, because these searches were stopped and continued (Section 8). Row (i) is unfinished (6\% on January 3) and is not part of Theorem 4.}\label{t3}
\begin{tabular}{@{}lrrrrrrrr@{}}\toprule
Row & \(K\) & \(B\) & Core \(M\) & Run \(R\) & Number of grids & Steps & Given up & Checked \\ \midrule
(a) & 8 & 20 & 4 & none & 2,298,460,893,627 & \(2.6\times 10^{14}\) & 0 & 440 \\
(b) & 8 & 20 & none & 7 & 141,650,361,761 & \(3.6\times 10^{13}\) & 0 & 81 \\
(c) & 8 & 20 & 6 & 3 & 1,709,281,769,466 & \(2.3\times 10^{14}\) & 0 & 359 \\
(d) & 8 & 24 & 3 & none & 10,849,662,595,040 & \(1.7\times 10^{15}\) & \(\le 99\) & 3,187 \\
(e) & 8 & 24 & none & 7 & 1,883,035,274,738 & \(6.8\times 10^{14}\) & \(\le 101\) & 475 \\
(f) & 8 & 26 & 6 & 7 & 4,900,479,525,127 & \(1.4\times 10^{15}\) & \(\le 523\) & 2,486 \\
(g) & 5 & 30 & none & none & 120,882,718,940 & \(6.1\times 10^{13}\) & 3 & 1 \\
(h) & 5 & 40 & none & none & 1,447,944,667,104 & \(1.5\times 10^{15}\) & \(\le 3{,}510\) & 1,125 \\
(i) & 8 & 20 & none & none & (unfinished) &  &  &  \\
\bottomrule\end{tabular}\end{table}

Rows (a), (b) and (c) do not require a waiting condition. Row (i) would include these three rows.

\begin{corollary}

There is no regular spiral with at most 8 cells, at most 4 core cells and at most 20 irregular growth events.
\end{corollary}

These are the values for grids 9, 9b and 9c. Thus, an 8-cell spiral cannot have the same numbers of core cells and irregular growth events as these three grids. Row (f) covers the values of 9d to 9g (6 core cells and 24 irregular growth events), but only under the run condition and apart from the grids that were given up (at most 523).

Theorem 4 does not state that 8-cell spirals do not exist. Among the larger known grids, there are some with more irregular growth events than we cover. Furthermore, we cannot say how likely it is that the run condition excludes an actual example of such a spiral.

\textbf{Earlier work (shorter waiting period).} Initially we abandoned grids after \(5\,(w+h+10)\) steps without a growth event. Using this limit we completed a search for 8-cell grids with \(B=20\) and no further conditions (11,777,858,129,215 grids), for 7-cell grids with \(B=24\), and for 6-cell grids with \(B=28\). No spiral was found. However, Table~\ref{t2} shows that grids 9d to 9g wait longer than this, and so such a search would have missed them. Consequently, we do not use these results in Theorem 4.

\section{Near misses}

No grid passed our search, but some came close. For each 8-cell grid, our program records the longest sequence of regular corners without an irregular growth event between them. Figure~\ref{f2} shows how many grids achieved each length in search (a). Between 12 and 30 regular corners, the number of grids decreases by a factor of approximately 2.7 on average for each additional corner. A true spiral would have infinitely many.

The longest sequence that we found, in search (f), has 36 regular corners. The grid, in reading order, is \[(1,3),\ (2,-1),\ (2,10),\ (-4,-5),\ (8,-6),\ (16,8),\ (22,13),\ (33,7).\] Its highway commences at step 31,375 (see Figure~\ref{f1}). Table~\ref{t4} lists the best grids. We re-ran each of them with a separate program until the highway had repeated for more than 80,000 steps.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{boards.png}\caption{(a) The 9-cell grid 9 builds a square spiral. (b) The 8-cell grid with 36 regular corners abandons its spiral and then builds a highway, which commences at step 31,375. Visited cells are gray, and cells that are black at the end are dark. Circles represent initial black cells.}\label{f1}\end{figure}

\begin{table}[htbp]\small\centering\caption{8-cell grids with many regular corners in a row.}\label{t4}
\begin{tabular}{@{}rlr@{}}\toprule
\shortstack[r]{Regular\\corners} & Cells (reading order) & \shortstack[r]{Highway\\from step} \\ \midrule
36 & (1,3) (2,$-$1) (2,10) ($-$4,$-$5) (8,$-$6) (16,8) (22,13) (33,7) & 31,375 \\
33 & (0,$-$1) ($-$3,0) (1,1) ($-$10,1) (5,$-$5) (6,7) ($-$8,15) ($-$13,21) & 63,257 \\
32 & (6,$-$1) (6,2) (4,9) (11,$-$6) (11,$-$10) ($-$3,16) ($-$11,1) (1,$-$15) & 13,853 \\
32 & (0,$-$2) (9,6) ($-$1,$-$6) (9,$-$6) (8,$-$13) (9,$-$13) (9,$-$12) (12,$-$12) & 49,521 \\
31 & (0,$-$2) (6,6) (3,7) ($-$2,8) ($-$9,$-$10) ($-$12,$-$10) ($-$12,$-$3) ($-$8,$-$21) & 12,833 \\
\bottomrule\end{tabular}\end{table}

\begin{figure}[htbp]\centering\includegraphics[width=4.8in]{tally.png}\caption{Number of 8-cell grids by their longest sequence of regular corners, for search (a) in Table~\ref{t3}. Sequences of fewer than 12 regular corners are not counted by our program. No grid in this search has more than 32.}\label{f2}\end{figure}

\textbf{Two grids, one walk.} The first two grids in Table~\ref{t4} belong together, for the following reason.

\begin{lemma}

Let \(X\) be a grid with \(n\) cells.

(a) If \((0,0)\) is in \(X\), then the run on \(X\) after one step is equal (up to a shift and a rotation) to the run on a grid with \(n-1\) cells.

(b) If \((0,-1)\) is in \(X\), then there is a grid with \(n-1\) cells whose run after one step is equal (up to a shift and a rotation) to the run on \(X\).
\end{lemma}

\begin{proof}

(a) Langton's ant turns left on its first step and makes \((0,0)\) white, and so \(n-1\) black cells remain. (b) Make \((0,-1)\) white and let Langton's ant start there, facing west. It turns right, makes \((0,-1)\) black and moves to \((0,0)\), facing north. This is the start of the run on \(X\).
\end{proof}

The grid with 33 regular corners contains \((0,-1)\). By part (b), its walk already comes from a grid with 7 cells, and these are the first 7 cells of the grid with 36 regular corners. Here the cell \((x,y)\) of the better grid becomes \((-y,\,x-1)\). In other words, the better grid starts one step earlier, which saves a cell, and it uses the saved cell at \((33,7)\) to continue the spiral for a little longer.

By Lemma 2, a smallest non-highway grid contains neither \((0,0)\) nor \((0,-1)\). None of the seven grids in Table~\ref{t2} contains either of these cells, and so Lemma 2 does not shorten them.

\section{Three shortcuts for 5 cells}

Naskręcki \cite{r11} removes or replicates an empty diagonal strip between crossings of an ant walk. One ant walk can therefore settle infinitely many grids. He estimates that the first stage for 5-cell grids would require 100,000 to 150,000 hours on a graphics card. We investigated three ways of reducing this time. The first two were analyzed using randomly selected grids from the tree of 5-cell grids, where a random child was selected at each level of the tree. The averages below are weighted to represent all grids in the tree.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setlength{\itemsep}{2pt}
\item
  Copying walks. If the ant visits a cell on a highway and never again reads a cell older than this highway, then the remainder of its walk does not depend on these older cells and only needs to be calculated once. For 269,205 grids, in which a new cell could lie up to 14 periods out on a highway, \(9.7\%\pm 0.2\%\) of the steps could be saved.
\item
  Recognizing known endings. We analyzed the final turns prior to the commencement of a highway. For a second set of 101,540 grids, where all cells are read no more than one period after a highway commences, 2.3\% of the grids had the same final 1,000 turns as an earlier grid in the set. However, after the fifth cell an ant walk requires around 12,000 steps on average. Therefore, only a small saving would result.
\item
  Larger steps. Using a table of all \(4\times 4\) blocks, the ant can traverse a block in one operation, which covers around 4 steps on average. On one processor core this was 1.7 times quicker than performing individual steps. However, we did not analyze this method on a graphics card.
\end{enumerate}

Together, these ideas might halve the work, which would still be far too much for one computer. There may be better shortcuts that we have not found.

\section{The program and its checks}

All searches were carried out by one Python program, \texttt{langton3.py}, on a desktop computer with an AMD Ryzen 5 5600X processor and an NVIDIA GeForce RTX 5060 graphics card. The processor prepares the branches and the graphics card follows the grids. The program runs at about \(10^{10}\) to \(2\times 10^{10}\) steps per second. It can be stopped at any time and continues from its last save. Row (a) of Table~\ref{t3} is the command

\texttt{python\ langton3.py\ -\/-levels\ repair84:20}

and the other rows are, in order, \texttt{run887:20}, \texttt{run863:20}, \texttt{repair83:24}, \texttt{run887:24}, \texttt{run867:26}, \texttt{repair55:30}, \texttt{repair55:40} and \texttt{repair88:20}.

\textbf{Checks.} Each time the program starts, the graphics card must reproduce known numbers of grids and steps exactly, or it is not used. The program also finds known grids again: from the first 6 cells of 9d it finds 9d to 9g. Since December 29, the processor has repeated finished branches with its own code while the search runs. For rows (a) to (h) it repeated 8,154 branches, and each one gave the same numbers of grids and steps. Grids returned by the graphics card are now also tested, and if one of them does not belong to the tree, its branch is done again.

\textbf{Known problems.} On December 29, the graphics card returned a grid that did not belong to the tree, six times within a few minutes, and the program stopped using it. We do not know the cause. The checks above were added afterwards. Rows (a) and (b) were first finished before that day, and so we searched both again from the start on January 3, with these checks. Both rows gave exactly the same numbers of grids and steps as before. This comparison also revealed an error in our counts of regular corners: after a search is stopped and continued, unfinished branches are searched again, and their grids were counted twice. The numbers of given-up grids are recorded in the same way, and so they are only upper limits for rows (d), (e), (f) and (h). Theorem 4 is not affected, because a repeated branch cannot hide a spiral, and the numbers of grids and steps are only recorded for finished branches. Figure~\ref{f2} uses row (a), which was never interrupted and gave identical counts both times. Nobody else has repeated any of our searches, and none of them has been checked in a proof assistant.

\section{Older results}

Before the 9-cell grids were known, we proved several statements with a different method: a finite check that a run has entered the highway for good. In each case all grids were covered, which the program verified with a binomial count.

\begin{table}[htbp]\small\centering\caption{Older exhaustive results. Every grid in the table ends in a highway.}\label{t5}
\begin{tabular}{@{}p{3.1in}rp{2in}@{}}\toprule
Grids & Number & Status \\ \midrule
at most 4 black cells in the \(21\times 21\) square around Langton's ant & 1,568,894,692 & contained in \cite{r11} \\
at most 5 black cells in the \(13\times 13\) square around Langton's ant & 1,115,838,894 & contained in \cite{r12} \\
Cai's 12 cells, three removed, at most two added in the \(101\times 101\) square & 11,427,576,380 & contained in \cite{r13}, which has no square \\
each of the two 10-cell grids of \cite{r6}, three removed, at most two added in the \(101\times 101\) square & 10,600,638,864 & we know of no other proof \\
\bottomrule\end{tabular}\end{table}

\section{Limits and open problems}

Our results concern one kind of spiral and a limited number of irregular growth events. They show where a smaller example does not lie, and this may save others from searching there again. They are not evidence that \(N_{\min}=9\). The following questions are open.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setlength{\itemsep}{2pt}
\item
  Is there a number \(B_0\) such that every regular spiral with at most 8 cells has at most \(B_0\) irregular growth events? With such a bound, Theorem 3 would reduce the question for regular spirals to a finite computation.
\item
  Must a smallest non-highway grid be a regular spiral?
\item
  Do the grids that were given up in rows (d) to (h) ever grow again? They can be followed one by one.
\item
  Can Theorem 4 be reproduced with an independent program?
\item
  Is there an argument for a lower bound on \(N_{\min}\) that is not a case analysis?
\end{enumerate}

\section*{Use of AI}

The program, the computations and drafts of this text were made with Claude (Anthropic), under the author's direction. The idea of separating core cells from repairs, and the observation that the shorter waiting period misses 9d to 9g, came from a report by a second Claude model (Fable 5.2). The mathematical statements have not yet been reviewed by an independent expert.

\section*{Acknowledgments}

This work depends on the grids and proofs published by Benjamin Gundersen, Peiyuan Cai, offroad-ant, Henrique Balieiro and Bartosz Naskręcki. Naskręcki's survey \cite{r4} made it possible to follow a very fast development.

\end{document}